\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,needspace}
\usepackage[margin=27mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{22,70,104}
\usepackage[colorlinks=true,allcolors=linkink,pdfauthor={Etsuo Kato},pdftitle={Minimal semialgebraic realizations and rational prediction for scalar mixtures of Mahler partial products}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\title{\LARGE\bfseries Minimal semialgebraic realizations\\and rational prediction for scalar mixtures\\of Mahler partial products}
\author{Etsuo Kato}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We study $s$ partial products driven by the same coordinatewise $q$th-power map on $d\ge2$ multiplicatively independent real inputs in $(0,1)$. For distinct positive real parameters, every scalar mixture with all weights nonzero requires exactly $D=d+s$ state coordinates to reproduce a tail by a semialgebraic system. Every nonzero real polynomial in $D$ consecutive outputs vanishes at only finitely many starting times, whereas a polynomial relation of length $D+1$ holds everywhere. The proof combines orbit density with a formal coefficient argument for observation rank. We characterize rational prediction by field membership. With one input the least prediction length equals the minimum state dimension for one product and exceeds it by one for every mixture of two or more products. For a single product with $d\ge2$, the least rational prediction length is $D$ for $(q,d)=(2,2),(2,3),(3,2)$ and $D+1$ in every other case.

\end{abstract}
\smallskip\small
\noindent \textbf{Keywords.} Mahler products, semialgebraic realization, observation field, Zariski density, rational prediction.

\noindent \textbf{MSC 2020.} 93B15, 14P10, 39A10.

\normalsize

\section{The problem and the result}

We take $\mathbb N=\{0,1,\ldots\}$. Let $q\ge2$ and $d\ge2$ be integers. Fix multiplicatively independent real numbers $\alpha_1,\ldots,\alpha_d$ in $(0,1)$, and distinct positive real numbers $c_1,\ldots,c_s$, where $s\ge1$. Write
\begin{equation}\label{eq:1}
x_{j,n}=\prod_{m=0}^{n-1}\left(1+c_j\sum_{i=1}^d\alpha_i^{q^m}\right),
\qquad
y_n=\sum_{j=1}^s b_j x_{j,n},\qquad b_j\in\mathbb R\setminus\{0\}.
\end{equation}

Multiplicative independence means that $\prod_i\alpha_i^{k_i}=1$ with $k_i\in\mathbb Z$ forces every $k_i=0$. An empty product equals one. For example, with $q=d=s=2$, inputs $1/2,1/3$, parameters $1,2$, and weights $1,-1$, the first output is zero. We will see that the single sequence of differences still requires four coordinates.

A semialgebraic realization of a tail of a sequence $y$ consists of a state $\xi_0\in\mathbb R^M$, a semialgebraic update $U$ and a semialgebraic observation $H$, possibly on partial semialgebraic domains, such that for some $n_0\ge0$
\[
\xi_{i+1}=U(\xi_i),\qquad H(\xi_i)=y_{n_0+i}\quad(i\ge0).
\]

All displayed evaluations must be defined. Real parameters are unrestricted, the maps are fixed, and no convergence of the states is required. The dimension is the ambient coordinate count $M$. Denote its minimum by $D_{\rm sa}(y)$. For vector outputs use the same definition with vector-valued $H$.

\Needspace{5\baselineskip}
\begin{theorem}\label{th:1.1}

For~\eqref{eq:1}, put $D=d+s$. Then

\begin{enumerate}
\item $D_{\rm sa}(y)=D$.
\item For every infinite $I\subseteq\mathbb N$, the windows $(y_n,\ldots,y_{n+D-1})$ with $n\in I$ are Zariski dense in $\mathbb R^D$. Equivalently, each nonzero polynomial in $D$ consecutive outputs vanishes at only finitely many starting times.
\item There is a nonzero polynomial over $\mathbb R$ vanishing on every window of length $D+1$. Thus the least length admitting a polynomial relation on any tail is exactly $D+1$.
\end{enumerate}

\end{theorem}

The lower bound in part 1 holds even when the competing system is allowed to depend on the whole given orbit. The upper bound is attained by a polynomial system. We impose no requirement that a relation in part 3 be linear in its last variable.

For each positive integer $N$ write $[N]z=(z_1^N,\ldots,z_d^N)$. Set $P_j(z)=1+c_j\sum_i z_i$ and
\begin{equation}\label{eq:2}
T(z,x)=\big([q]z,(x_j P_j(z))_{j=1}^s\big),\qquad
h(z,x)=\sum_j b_j x_j.
\end{equation}

Start at $(\alpha,\mathbf1)$. Write $z^{(n)}=[q^n]\alpha$ with components $z_{i,n}=\alpha_i^{q^n}$. The resulting outputs are~\eqref{eq:1}.

\Needspace{5\baselineskip}
\begin{corollary}\label{th:1.2}

The minimum dimension for simultaneous reproduction of the $s$ products is $d+s$.

\end{corollary}

\Needspace{3\baselineskip}
\begin{proof} Any such realization also gives their sum. For the upper bound use the state update in~\eqref{eq:2} with observation $x$.
\end{proof}

\subsection*{Context}

For algebraic data, Kato \cite[Proposition 5.2]{KatoMahler} gives the product realization and convergence orders. The filtration in \cite{KatoMahler} counts variables per Mahler system generating a limiting value. Here we count coordinates needed to reproduce the terms themselves. We do not use the arithmetic independence theorem \cite[Theorem 1.2]{KatoMahler}. Already for $s=1$ in the setting of \cite[Proposition 5.3]{KatoMahler}, there is no $C^\infty$ scalar recurrence near the limit on a tail, hence no real analytic one. Thus the analytic orbit theorem of \cite{KatoLocal} does not directly cover even this case. We make no such regularity claim for mixtures with multiple terms. Lemma~\ref{th:2.2} recalls the window argument in \cite[proof of Theorem 2.1]{KatoLocal}.

Cancelling polynomials for polynomial recursive sequences are studied in \cite[Theorem 11]{Cadilhac}. For rational recursion see \cite[Theorems 5--6, arXiv numbering]{Clemente}, where the rational prediction result uses symbolic initial values. Observation algebras and Jacobian tests appear in Sontag's work on polynomial systems with inputs \cite{Sontag}. Related links between state dimension and transcendence degree occur in rational and Nash realization theory \cite{NemcovaSchuppen,NemcovaPetreczky}. Our task is to prove full rank for every allowed mixing vector and to show that specialization to one prescribed orbit preserves the resulting lower bound, even for semialgebraic competitors.

\section{Observation windows}

Consider the system~\eqref{eq:2}. The Jacobian of $T$ is block triangular with determinant $\prod_i(qz_i^{q-1})\prod_j P_j(z)$, a nonzero polynomial. Consequently $T$ is dominant and pullback is injective on the rational function field.

\Needspace{5\baselineskip}
\begin{lemma}[First relation]\label{th:2.1}

Let $T$ be a dominant polynomial self-map of $\mathbb R^D$, and $h$ a nonconstant polynomial. Put $h_n=h\circ T^n$ and let $r$ be the transcendence degree over $\mathbb R$ of the field generated by all $h_n$. Then $h_0,\ldots,h_{r-1}$ are algebraically independent and $h_0,\ldots,h_r$ are dependent.

\end{lemma}

\Needspace{3\baselineskip}
\begin{proof} Let $m$ be the least index for which $h_0,\ldots,h_m$ are algebraically dependent. Since $h$ is nonconstant and the ambient field has transcendence degree $D$, we have $1\le m\le D$. Then $h_m$ is algebraic over the preceding $m$ observations. Injective pullback by every iterate carries a polynomial equation with nonzero leading coefficient to one with nonzero leading coefficient. Thus each $h_{m+j}$ is algebraic over $h_j,\ldots,h_{m+j-1}$. Transitivity of algebraicity gives $r=m$.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[Passing to a single orbit]\label{th:2.2}

In the setting of Lemma~\ref{th:2.1} fix $\xi\in\mathbb R^D$. Suppose $\{T^n\xi:n\in I\}$ is Zariski dense for every infinite $I\subseteq\mathbb N$. The length-$r$ output windows starting in any such $I$ are Zariski dense in $\mathbb R^r$. Every semialgebraic realization of a tail has dimension at least $r$.

\end{lemma}

\Needspace{3\baselineskip}
\begin{proof} Composing a window relation with $(h_0,\ldots,h_{r-1})$ gives a polynomial vanishing on the indicated dense set, contrary to independence. For a competing realization of dimension $M$, the map
\[
\xi'\longmapsto (H(\xi'),H(U\xi'),\ldots,H(U^{r-1}\xi'))
\]
on its common domain has semialgebraic image of dimension at most $M$ \cite[\S{}2.8]{BCR}. If $M<r$, this image has empty interior and lies in a proper algebraic subset. Indeed, write it as a finite union of basic sets given by polynomial equalities and strict inequalities. Each nonempty piece must have a nonzero defining equality, since otherwise it is open. Multiplying one such polynomial per piece gives a contradiction to density of the window tail.
\end{proof}

\section{Density for the prescribed initial data}

\Needspace{5\baselineskip}
\begin{proposition}\label{th:3.1}

For every nonzero $G\in\mathbb R[z,x]$, the value $G(T^n(\alpha,\mathbf1))$ is nonzero for all sufficiently large $n$. In particular every infinite set of times gives a Zariski dense set of states.

\end{proposition}

\Needspace{3\baselineskip}
\begin{proof} On the open unit polydisc put
\[
F_j(z)=\prod_{m\ge0}P_j([q^m]z),\qquad K_j(z)=1/F_j(z)
\]
with the reciprocals taken near zero. On $|z_i|\le\rho<1$ the deviations of the factors from one are bounded by $d|c_j|\rho^{q^m}$, a summable sequence. Thus the products are analytic, $F_j(0)=1$, and $F_j(z)=P_j(z)F_j([q]z)$.

\medskip\Needspace{3\baselineskip}\noindent \textbf{Functional independence.} We use a minimal-relation argument of the type occurring in Mahler's method (see \cite{Kubota} for background). If the germs $F_j$ were algebraically dependent over $\mathbb C(z)$, choose a relation $\sum_\beta a_\beta(z)F^\beta=0$ with the fewest nonzero terms, normalizing $a_{\beta_0}=1$. There are at least two terms. Substitution of $[q]z$ followed by multiplication by $P^{\beta_0}$ replaces $a_\beta(z)$ by $a_\beta([q]z)P^{\beta_0-\beta}$. Subtraction eliminates the normalized term, so all coefficients must agree by minimality. For any other supported $\beta$ we obtain
\begin{equation}\label{eq:3}
\prod_j P_j^{\epsilon_j}=\frac{R(z)}{R([q]z)},\qquad
\epsilon=\beta_0-\beta\ne0,\quad R=a_\beta\in\mathbb C(z)^\times .
\end{equation}

Fix $j$, choose a nontrivial $q$th root of unity $\omega$, and for $\eta=1,\omega$ put
\[
Q_k^\eta=1+c_j\left(\eta z_1^{q^k}+\sum_{i=2}^d z_i^{q^k}\right),\qquad k\ge0 .
\]

Each $Q_k^\eta$ is irreducible. As a polynomial in $z_1$ it has constant leading coefficient and constant term $g=1+c_j\sum_{i=2}^d z_i^{q^k}$. Since $d\ge2$, $g$ is nonconstant. Its $z_2$-derivative is a nonzero multiple of $z_2^{q^k-1}$ and $g|_{z_2=0}$ is not identically zero. Thus $g$ is coprime to this derivative and is squarefree. Eisenstein's criterion at any irreducible factor of $g$ applies since all intermediate coefficients vanish.

As $Q_k^\eta([q]z)=Q_{k+1}^\eta(z)$, we claim
\[
\operatorname{ord}_{Q_{k+1}^\eta}\big(A([q]z)\big)
=\operatorname{ord}_{Q_k^\eta}(A)
\qquad(A\in\mathbb C(z)^\times).
\]

Indeed, if $Q_{k+1}^\eta$ divides $A([q]z)$ for a polynomial $A$, the quotient is invariant under independent multiplication of the coordinates by $q$th roots of unity. It is therefore a polynomial in $z_1^q,\ldots,z_d^q$, so $Q_k^\eta$ divides $A$. Factoring out powers and passing to quotients proves the order assertion.

For $k\ge1$ the degree exceeds one, so~\eqref{eq:3} gives $\operatorname{ord}_{Q_k^\eta}R=\operatorname{ord}_{Q_{k-1}^\eta}R$. The degrees grow without bound, forcing all these orders, including those at $k=0$, to vanish. Now $R([q]z)$ has equal orders at $Q_0^1=P_j$ and $Q_0^\omega$ by the symmetry $z_1\mapsto\omega z_1$. The latter is not associated to any $P_i$. Both constant terms are one, so proportionality would give equality. The $z_2$ coefficients would force $c_i=c_j$, and the $z_1$ coefficients would then force $\omega=1$. Comparing orders in~\eqref{eq:3} yields $\epsilon_j=0$ for every $j$, a contradiction.

\medskip\Needspace{3\baselineskip}\noindent \textbf{Evaluation on the orbit.} Put $X_j=F_j(\alpha)>0$. For all sufficiently large $n$, splitting the product gives $x_{j,n}=X_jK_j(z^{(n)})$. Functional independence is preserved under reciprocation and nonzero constant scaling, so
\[
\Phi(z)=G(z,X_1K_1(z),\ldots,X_sK_s(z))=\sum_u\phi_u z^u
\]
is a nonzero analytic germ. Put $\lambda_i=-\log\alpha_i$. The weights $\lambda\cdot u$ are distinct by multiplicative independence, and only finitely many lie below any bound since $\lambda_i>0$. Let $u_*$ minimize the weight on the support. Then
\[
e^{q^n\lambda\cdot u_*}\Phi(z^{(n)})\longrightarrow\phi_{u_*}\ne0 .
\]

Indeed, after scaling, each other term tends to zero and is dominated in absolute value by its scaled magnitude at a fixed sufficiently late time, when the series converges absolutely. This proves the proposition.
\end{proof}

\medskip\Needspace{3\baselineskip}\noindent \textbf{Remark.} For $d\ge2$ the same proof allows distinct nonzero real $c_j$ provided $P_j(z^{(n)})\ne0$ for all $j,n$. Summability then gives $X_j\ne0$. Section~4 also applies under these hypotheses, even if $\sum_j b_jX_j=0$.

\section{Scalar observation rank}

We give a formal argument. Its use of arbitrarily large shifts avoids any need to predict which numerical minors vanish at the given initial point.

\Needspace{5\baselineskip}
\begin{lemma}[Separation of coefficient blocks]\label{th:4.1}

Let $E$ be a field of characteristic zero. For every $u\in\mathbb N^d$ let $A_u,B_u\in E[[z_1,\ldots,z_d]]$. Suppose that for an unbounded set of positive integers $N$,
\begin{equation}\label{eq:4}
\sum_{u\in\mathbb N^d} z^{Nu}(A_u+N B_u)=0
\end{equation}
as formal power series, with $N$ interpreted as $N\cdot1_E$ in the coefficient field. Then all $A_u,B_u$ vanish.

\end{lemma}

\Needspace{3\baselineskip}
\begin{proof} Induct on $|u|=\sum_i u_i$. Fix any multi-index $v$. For $N>\max_i v_i$, only indices $u'$ with $u'_i\le u_i$ for every $i$ can contribute to the coefficient at $Nu+v$. If $u'\ne u$ their total degree is smaller and the corresponding series vanish by induction. Hence $[z^v]A_u+N[z^v]B_u=0$ for infinitely many $N$. Both coefficients vanish. This includes the base case $u=0$.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{th:4.2}

For~\eqref{eq:2} the field $\mathbb R(h_n:n\ge0)$ has transcendence degree $d+s$.

\end{proposition}

\Needspace{3\baselineskip}
\begin{proof} This argument also works for $d=1$. Use the products of Section~3 as formal units and write $K_j(z)=\sum_u a_{ju}z^u$. Only finitely many product factors affect each fixed degree. Change coordinates by $w_j=b_jx_j F_j(z)$. The inverse is $x_j=w_jK_j(z)/b_j$. These substitutions give inverse maps on the corresponding power series rings with coefficients polynomial in $x$ or $w$. The Jacobian determinant $\prod_j b_jF_j(z)$ is a unit. Cancellation of the first $n$ factors gives
\begin{equation}\label{eq:5}
h_n=\sum_j w_j K_j([N]z),\qquad N=q^n .
\end{equation}

Work over the fraction field of $E[[z]]$ with $E=\mathbb R(w_1,\ldots,w_s)$. Use the $s$ partial derivatives in $w$ and the $d$ Euler derivatives $z_i\partial_{z_i}$ at fixed $w$. Suppose the rows of derivatives of~\eqref{eq:5} fail to span a space of dimension $d+s$. There is a common nonzero annihilating column, since the ambient vector space is finite dimensional. Clearing a single common denominator gives entries $v_j,t_i\in E[[z]]$. Applying the rows yields~\eqref{eq:4} with
\[
A_u=\sum_j v_j a_{ju},\qquad
B_u=\left(\sum_i u_i t_i\right)\sum_j w_j a_{ju}.
\]

The entries of the column multiply the derivatives after differentiation. They do not depend on $N$. Lemma~\ref{th:4.1} makes both expressions zero for every $u$.

For the $i$th standard basis vector $\mathbf e_i$ one has $a_{j,\mathbf e_i}=-c_j$. Since $\sum_j c_jw_j$ is a nonzero element of $E$, this gives $t_i=0$ for each $i$. At $u=m\mathbf e_1$ the coefficient $a_{j,u}$ is a polynomial $p_m(c_j)$ of degree $m$ with leading coefficient $(-1)^m$. Indeed the coefficient of $z_1^m$ in $\prod_{\ell\ge0}(1+c_jz_1^{q^\ell})^{-1}$ has a term of degree $m$ in $c_j$ only from the factor $\ell=0$. The evaluation matrix for $p_0,\ldots,p_{s-1}$ at the distinct $c_j$ is an invertible triangular change of a Vandermonde matrix. Thus all $v_j=0$, a contradiction.

Some finite set of $D$ rows therefore has nonzero determinant. Passing back to ordinary derivatives in $(z,x)$ multiplies by invertible matrices over the fraction field, including the diagonal factors from the Euler derivatives. The substitution embeds $\mathbb R[z,x]$ into $\mathbb R[w][[z]]$ by the inverse formulas above. Hence the original polynomial determinant is nonzero. If the selected observations satisfied a nonzero polynomial relation of least total degree, differentiation and invertibility would force every partial derivative of the relation to vanish on them. In characteristic zero at least one derivative is a nonzero polynomial of smaller degree, a contradiction.
\end{proof}

\Needspace{3\baselineskip}
\begin{proof}[Proof of Theorem~\ref{th:1.1}] Proposition~\ref{th:4.2} and Lemma~\ref{th:2.1} give independence of the first $D$ observations and dependence of the first $D+1$. Proposition~\ref{th:3.1} and Lemma~\ref{th:2.2} give density for every infinite set of starting times and the lower bound on every tail. Equation~\eqref{eq:2} gives the matching upper bound and the polynomial relation of length $D+1$ holds at all times.
\end{proof}

\section{Vector observations and the one-input case}

\medskip\Needspace{3\baselineskip}\noindent \textbf{Alternative proof of the lower bound in Corollary~\ref{th:1.2}.} Consider the vector output. Its current value and $d$ further observations of the first product recover the $d$ power sums
\[
\frac{x_{1,n+\ell+1}/x_{1,n+\ell}-1}{c_1}
=\sum_i z_{i,n}^{q^\ell},\qquad 0\le\ell<d .
\]

The Jacobian determinant of these sums is nonzero as a polynomial since each permutation gives a distinct monomial. Together with the $s$ current coordinates $x_j$ these sums thus form $d+s$ independent polynomials. By Proposition~\ref{th:3.1} their values are Zariski dense. Applying the semialgebraic image argument of Lemma~\ref{th:2.2} to the same ratios gives the lower bound. This argument uses ratios of an individual product which a scalar mixture need not supply.\qed

The independence hypothesis on the inputs matters. If $\alpha_2=\alpha_1^2$ and $d=2$, a single input coordinate generates both powers. Equal parameters can be merged and zero total weights removed.

\Needspace{5\baselineskip}
\begin{proposition}[One input]\label{th:5.1}

Let $d=1$ in~\eqref{eq:1}, with $0<\alpha=\alpha_1<1$, distinct positive $c_j$ and nonzero $b_j$. The scalar and simultaneous minimum dimensions both equal
\[
D_*=\begin{cases}
s,&q=2\text{ and some }c_j=1,\\
s+1,&\text{otherwise}.
\end{cases}
\]

Parts 2 and 3 of Theorem~\ref{th:1.1} hold for the scalar output with $D_*$ in place of $D$.

\end{proposition}

\Needspace{3\baselineskip}
\begin{proof} First omit the exceptional parameter $1$ if $q=2$. For the remaining products, a dependence would again give~\eqref{eq:3}. Let $\nu(t)=\operatorname{ord}_t R$ for $t\in\mathbb C^\times$. Since $t\mapsto t^q$ has nonzero derivative there,
\[
\nu(t)-\nu(t^q)=
\begin{cases}
\epsilon_j,&t=\rho_j=-1/c_j,\\
0,&\text{otherwise}.
\end{cases}
\]

Every iterated root of a nonreal number is nonreal. All those roots have the same order as the original point, and their number at depth $k$ is $q^k$. Finite support forces order zero. Hence any point with a nonreal $q$th root also has order zero. For $q\ge3$ this applies to both $\rho_j$ and $\rho_j^q$. For $q=2$ it applies to $\rho_j$, while $\rho_j^2$ has infinitely many distinct successive positive square roots because $\rho_j^2\ne1$. Their common order is again zero. Thus every $\epsilon_j=0$, proving independence.

Without an exceptional parameter the evaluation argument of Proposition~\ref{th:3.1} and Section~4 now apply unchanged. Otherwise relabel so that $q=2$ and $c_1=1$. Telescoping gives $x_{1,n}=(1-z^{(n)})/(1-\alpha)$. Delete $x_1$ from~\eqref{eq:2} and use the polynomial observation
\[
\widetilde h=C(1-z)+\sum_{j=2}^s b_jx_j,\qquad C=b_1/(1-\alpha).
\]

The reduced system starts at $(\alpha,\mathbf1_{s-1})$. Its Jacobian determinant $2z\prod_{j=2}^s P_j(z)$ is nonzero as a polynomial, so it is dominant in $s$ coordinates. The evaluation argument applies to the remaining products, even when their list is empty. For $N=2^n$ its iterated observation in the coordinates of Section~4 is
\[
C(1-z^N)+\sum_{j=2}^s w_j K_j(z^N).
\]

In the annihilator argument of Proposition~\ref{th:4.2} the coefficient $B_1$ is now $t_1(-C-\sum_{j=2}^s c_jw_j)$. Lemma~\ref{th:4.1} forces $t_1=0$ because $C+\sum_{j=2}^s c_j w_j$ has nonzero constant term $C$ as a polynomial in the independent $w_j$, hence is nonzero in $\mathbb R(w_2,\ldots,w_s)$. The equations $A_m=0$ for $0\le m<s-1$ eliminate the remaining entries by the same Vandermonde argument. For $s=1$ there are no remaining entries and the observation $C(1-z)$ itself has rank one. This proves rank $s$, so Lemmas~\ref{th:2.1} and~\ref{th:2.2} give the scalar conclusions. For simultaneous output the reduced state supplies every product, and their sum gives the matching lower bound.
\end{proof}

\section{Rational prediction}

A predictor of length $L\ge1$ consists of fixed real polynomials $A_L,B_L$ in $L$ variables such that, for all sufficiently large $n$, the window $Y_n=(y_n,\ldots,y_{n+L-1})$ satisfies both $B_L(Y_n)\ne0$ and $y_{n+L}=A_L(Y_n)/B_L(Y_n)$.

\Needspace{5\baselineskip}
\begin{proposition}\label{th:6.1}

Under the hypotheses of Theorem~\ref{th:1.1} put $\mathcal F_L=\mathbb R(h_0,\ldots,h_{L-1})$ and $\mathcal K=\mathbb R(z,x)$. The least rational prediction length is finite and satisfies
\[
D\le L_{\min}=\min\{L\ge1:h_L\in\mathcal F_L\}
\le D+\lfloor\log_2[\mathcal K:\mathcal F_D]\rfloor .
\]

In particular it is independent of the admissible tuple $\alpha$ for fixed $q,d,c,b$.

\end{proposition}

\Needspace{3\baselineskip}
\begin{proof} Write $W_L=(h_0,\ldots,h_{L-1})$. A predictor makes $B_L(W_L)h_L-A_L(W_L)$ vanish on a tail of states, so Proposition~\ref{th:3.1} makes it identically zero. The polynomial $B_L(W_L)$ is nonzero since it takes nonzero values on that tail. Conversely, membership in $\mathcal F_L$ supplies such an identity with $B_L(W_L)$ a nonzero state polynomial. Proposition~\ref{th:3.1} guarantees that the denominator is nonzero at every sufficiently late time, which density alone would not guarantee. Independence of $h_0,\ldots,h_{D-1}$ excludes $L<D$.

By Proposition~\ref{th:4.2} and Lemma~\ref{th:2.1} these first $D$ observations form a transcendence basis of $\mathcal K$. Thus $\mathcal K/\mathcal F_D$ is algebraic and finitely generated, hence finite. Every strict step $\mathcal F_L\subsetneq\mathcal F_{L+1}$ for $L\ge D$ at least doubles the degree over $\mathcal F_D$. The first equality occurs within the stated bound and is equivalent to $h_L\in\mathcal F_L$. Once equality holds, pullback by $T$ maps $\mathcal F_L$ into itself, so all later observations belong to it.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}[Explicit degree bound]\label{th:6.2}

Under the hypotheses of Proposition~\ref{th:6.1},
\[
[\mathcal K:\mathcal F_D]\le\prod_{n=0}^{D-1}\delta_n,\qquad
\delta_n=\deg h_n=1+\frac{q^n-1}{q-1}.
\]

\end{corollary}

\Needspace{3\baselineskip}
\begin{proof} The degrees of the product factors add, and leading terms from different products involve different $x_j$. We give a dimension count for the degree bound. Multiply every member of a basis of $\mathcal K$ over $\mathcal F_D$ by the same nonzero polynomial clearing all denominators. This multiplication is an invertible $\mathcal F_D$-linear map, so we obtain $m=[\mathcal K:\mathcal F_D]$ independent polynomials $g_j$ of degrees at most some $B$. For $N\ge1$, the products
\[
g_j\prod_{i=0}^{D-1}h_i^{a_i},\qquad a_i\in\mathbb N,\quad
\sum_i\delta_i a_i\le N
\]
are linearly independent over $\mathbb R$ by basis independence and algebraic independence of the observations. They lie in a space of dimension $\binom{N+B+D}{D}$. The number of exponent vectors divided by $N^D$ tends by Riemann sums to the volume $1/(D!\prod_i\delta_i)$ of the weighted simplex. Dividing the dimension inequality by $N^D$ and taking limits proves the bound.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}[One input]\label{th:6.3}

Proposition~\ref{th:6.1} holds in the setting of Proposition~\ref{th:5.1} with $D_*$ and the corresponding state system.

\end{corollary}

\Needspace{3\baselineskip}
\begin{proof} Proposition~\ref{th:5.1} supplies independence and eventual nonvanishing on the relevant state space, so the same field argument applies. In the exceptional case use $\widetilde h$ and $\mathcal K=\mathbb R(z,x_2,\ldots,x_s)$. The substitution $x_j=C x'_j$ commutes with the update since each product coordinate evolves linearly in itself. Dividing the observation by $C$ then removes both $\alpha$ and $b_1$ without changing field membership.
\end{proof}

\Needspace{5\baselineskip}
\begin{theorem}[Exact prediction length for one product]\label{th:6.4}

Let $s=1$ and $d\ge2$ under the hypotheses of Theorem~\ref{th:1.1}. Then $D=d+1$ and
\[
L_{\min}=
\begin{cases}
D,&(q,d)\in\{(2,2),(2,3),(3,2)\},\\
D+1,&\text{otherwise}.
\end{cases}
\]

\end{theorem}

\Needspace{4\baselineskip}
\begin{proof} \textbf{Step 1. Reduction to symmetric functions.} Put $p_k=\sum_i z_i^k$, let $e_i$ be the elementary symmetric polynomials in $z$, and write $S=\mathbb R(e_1,\ldots,e_d)$. With $x=x_1$, we have $h_0=b_1x$ and $h_{\ell+1}/h_\ell=1+c_1p_{q^\ell}$ as rational functions. Consequently
\[
\mathcal F_L=\mathbb R(x,p_1,p_q,\ldots,p_{q^{L-2}})\quad(L\ge2).
\]

Dvornicich and Zannier \cite[Theorem 1.1]{DZ} show that $d+1$ power sums in $d$ variables with distinct positive exponents of greatest common divisor one generate the symmetric rational function field over $\mathbb Q$. The $d+1$ exponents $1,q,\ldots,q^d$ are distinct since $q\ge2$ and have joint greatest common divisor one since they include $1$. The rational expressions for the $e_i$ over $\mathbb Q$ remain valid over $\mathbb R$, so $\mathcal F_{D+1}=S(x)$. All observations belong to this field. By Proposition~\ref{th:6.1}, $L_{\min}\le D+1$, with $L_{\min}=D$ exactly when $\mathcal F_D=\mathcal F_{D+1}$, or equivalently
\begin{equation}\label{eq:6}
\mathbb R(p_1,p_q,\ldots,p_{q^{d-1}})=S .
\end{equation}

Indeed adjoining the independent variable $x$ cannot create a missing expression for an $e_i$, as is seen by clearing denominators and comparing any nonzero denominator coefficient in $x$.

\medskip\Needspace{3\baselineskip}\noindent \textbf{Step 2. The three equalities.} We always have $e_1=p_1$. For $q=2$, $e_2=(p_1^2-p_2)/2$, and in three variables $e_3=(p_4-p_2^2+2e_2^2)/(4e_1)$. For $q=3$ in two variables $e_2=(p_1^3-p_3)/(3e_1)$. These identities give~\eqref{eq:6} in all three indicated cases.

\medskip\Needspace{3\baselineskip}\noindent \textbf{Step 3. A test for failure of~\eqref{eq:6}.} Consider the complex polynomial map
\[
\Psi_d=(p_1,p_q,\ldots,p_{q^{d-1}}),\qquad
J_d(z)=\det\big(z_j^{q^i-1}\big)_{0\le i<d,\ 1\le j\le d}.
\]

Factoring $q^i$ out of row $i$ gives $\det D\Psi_d=q^{d(d-1)/2}J_d$. Suppose two points $\mathbf a,\mathbf b$ have equal images, are not permutations of each other and satisfy $J_d(\mathbf a)J_d(\mathbf b)\ne0$. By the complex inverse function theorem there are inverse branches near the common image taking values near $\mathbf a,\mathbf b$. Shrink the neighborhoods so that no permutation carries a point of one into the other, possible since the group is finite. If~\eqref{eq:6} held, the rational expressions for all $e_i$ would also hold over $\mathbb C$ after clearing denominators. The finitely many denominator polynomials have a nonzero product, whose zero set has empty complex interior. Choose a target in the common open neighborhood outside that zero set. Its two inverse images would have identical elementary symmetric functions, hence identical coordinate multisets, a contradiction. This use of nearby targets is essential since the original common image could itself be exceptional.

Such a pair persists in dimension $d+1$ by appending the same sufficiently large real number $t$ to each point, provided their power sums agree also at exponent $q^d$. In fact our pairs agree at every exponent $q^i$, $i\ge0$, and this property persists. The coefficient of $t^{q^d-1}$ in $J_{d+1}(\mathbf a,t)$ is $J_d(\mathbf a)$ by expansion in the last column, and similarly for $\mathbf b$. Choose $t$ outside the finite union of the two root sets so that both enlarged determinants are nonzero. Appending a common entry preserves the difference of the multisets.

\medskip\Needspace{3\baselineskip}\noindent \textbf{Step 4. Starting pairs.} For $q\ge4$ take $\omega=\exp(2\pi i/q)$ and $v=-1/(1+\omega)$. In two variables use
\[
\mathbf a=(1,v),\qquad \mathbf b=(\omega,\omega^2v).
\]

Their sums agree since $(\omega-1)+(\omega^2-1)v=0$, and their coordinatewise $q$th powers agree. As $|v|=1/(2\cos(\pi/q))<1$, the entries of modulus one differ and both determinants are nonzero by $J_2(z)=z_2^{q-1}-z_1^{q-1}$.

For $q=3$ take $\mathbf a=(1,2,-3)$ and $\mathbf b=\exp(2\pi i/3)\mathbf a$. For $q=2$ take $\mathbf a=(1,2,3,-6)$ and $\mathbf b=-\mathbf a$. In each case the sums vanish, the coordinatewise $q$th powers agree and the multisets differ. Direct expansion gives respectively
\[
J_3(1,2,-3)=17640,\qquad J_4(1,2,3,-6)=-3024000.
\]

Scaling by a nonzero constant multiplies each determinant row by a nonzero scalar, so $J_d(\mathbf b)\ne0$ as well. The extension step now excludes~\eqref{eq:6} for every remaining pair $(q,d)$.
\end{proof}

For example, when $q=4,d=2,s=1$, a polynomial relation already holds among four consecutive outputs, yet three outputs do not rationally determine the fourth on a tail. Four suffice to predict the fifth.

\medskip\Needspace{3\baselineskip}\noindent \textbf{Relation to Kakeya's problem.} In the terminology of Kakeya \cite{KakeyaI,KakeyaII}, \eqref{eq:6} asks whether the indices $C_{q,d}=\{1,q,\ldots,q^{d-1}\}$ give a fundamental system of power sums. Kakeya \cite[Theorem 2, p. 81]{KakeyaII} characterizes a \emph{normal} fundamental system, meaning that each initial segment of length $m$ is fundamental in $m$ variables, by additive closure of the complement in $\mathbb N$. Kakeya conjectured that every fundamental system is normal and noted that he had no proof \cite[p. 85]{KakeyaII}. In the language of numerical semigroups, Kakeya's conjecture states that the fundamental index sets are exactly the gap sets. See Wang \cite[Conjecture 1.5.1 and Corollary 5.2.1]{Wang} for this formulation and the two-variable result. In particular, the classification of the pairs $\{1,q\}$ is included in that result.

For the geometric progression $C_{q,d}$, Steps 2--4 show that fundamentality alone is equivalent to the same condition, namely that $\mathbb N\setminus C_{q,d}$ is closed under addition. Indeed, in the three positive cases of Step 2 the least positive element of the complement is respectively $3,3,2$ in the order $(2,2),(2,3),(3,2)$, and twice this element exceeds the largest selected index. In the other cases closure fails by $2+(q-2)=q$ for $q\ge4$, by $4+5=9$ for $q=3,d\ge3$, and by $3+5=8$ for $q=2,d\ge4$. The three positive cases thus follow directly from Kakeya \cite[Theorem 1, p. 79]{KakeyaII}.

Kakeya \cite[Theorem 2, p. 81]{KakeyaII} also excludes fundamentality at the first failing dimension for each $q$, namely $2$ for $q\ge4$, $3$ for $q=3$ and $4$ for $q=2$. At that dimension every shorter prefix is fundamental, so a fundamental system would be normal. The same conclusion follows from Wang \cite[Theorem 5.2.1]{Wang}, since the preceding prefix is a gap set but the full index set is not. In larger dimensions a shorter prefix already fails, and the criterion for normality alone no longer rules out fundamentality. The extension in Step 3 supplies this conclusion directly.

\Needspace{5\baselineskip}
\begin{theorem}[Exact prediction length for one input]\label{th:6.5}

In the setting of Proposition~\ref{th:5.1} the least rational prediction length is $D_*$ for $s=1$ and $D_*+1$ for $s\ge2$. More precisely, in the state field of Corollary~\ref{th:6.3},
\[
[\mathcal K:\mathcal F_{D_*}]=
\begin{cases}
(q^s-1)/(q-1),&\text{in the nonexceptional case},\\
2^{s-1},&q=2\text{ and some }c_j=1.
\end{cases}
\qquad \mathcal F_{D_*+1}=\mathcal K .
\]

\end{theorem}

\Needspace{4\baselineskip}
\begin{proof} \textbf{Step 1. Choice of coordinates.} Here $w_j$ denotes the weighted product coordinate $b_jx_j$, without the formal factor used in Section~4. In the nonexceptional case all indices $1,\ldots,s$ are free. In the exceptional case relabel so that $c_1=1$. Only $2,\ldots,s$ are free, and Proposition~\ref{th:5.1} gives $w_1=C(1-z)$ with $C=b_1/(1-\alpha)\ne0$. Write $I_{\rm free}$ for the free index set and $r=|I_{\rm free}|=D_*-1$. Thus $\mathcal K=\mathbb R(z,(w_j)_{j\in I_{\rm free}})$.

If $r=0$, then $s=1$ and $h_0=C(1-z)$ generates $\mathbb R(z)$, giving index and prediction length one. Assume $r\ge1$. Write $h_n$ for the iterated observation on the applicable state space and set
\[
k=\mathbb R(h_0,\ldots,h_{r-1}),\qquad
u_m=\sum_{j=1}^s c_j^m w_j,\qquad M_n=(q^n-1)/(q-1).
\]

Let $E_{n,m}$ be the elementary symmetric function of degree $m$ in $z,z^q,\ldots,z^{q^{n-1}}$, with $E_{n,0}=1$. In both systems
\begin{equation}\label{eq:7}
h_n=\sum_{m=0}^n E_{n,m}u_m,\qquad
E_{n,n}=z^{M_n},\qquad z^{M_m}\mid E_{n,m}.
\end{equation}

In the exceptional case this uses $(1-z)\prod_{i<n}(1+z^{2^i})=1-z^{2^n}$. The triangular equations for $n<r$ determine $u_0,\ldots,u_{r-1}$ over $k(z)$. After subtracting the known term $C(1-z)$ from each of these moments in the exceptional case, the Vandermonde matrix on the free parameters recovers the free coordinates. Thus $\mathcal K=k(z)$. Since $\mathcal K$ has transcendence degree $r+1$ over $\mathbb R$ and $k$ has at most $r$, the generators $h_0,\ldots,h_{r-1},z$ are algebraically independent over $\mathbb R$. In particular, $z$ is transcendental over $k$ and $h_0$ is transcendental over $\mathbb R$.

\medskip\Needspace{3\baselineskip}\noindent \textbf{Step 2. Polynomial dependence on $z$.} By~\eqref{eq:7}, $z^{M_m}u_m\in k[z]$ inductively for $m<r$. Write
\[
P(X)=\prod_{j\in I_{\rm free}}(X-c_j)=\sum_{\ell=0}^r P_\ell X^\ell,\qquad P_r=1 .
\]

For $m\ge r$ we have
\begin{equation}\label{eq:8}
\sum_{\ell=0}^r P_\ell u_{m-r+\ell}
=\sum_{j=1}^s c_j^{m-r}w_jP(c_j)
=\begin{cases}
0,&\text{nonexceptional},\\
P(1)C(1-z),&\text{exceptional}.
\end{cases}
\end{equation}

All free terms vanish because $P(c_j)=0$ for $j\in I_{\rm free}$. Only the constrained term with $c_1=1$ survives in the exceptional case. Multiplying~\eqref{eq:8} by $z^{M_m}$ extends the polynomial assertion by induction since $M_m$ increases. Equation~\eqref{eq:7} and its divisibility property now give $h_n\in k[z]$ for every $n$.

\medskip\Needspace{3\baselineskip}\noindent \textbf{Step 3. Degrees and field indices.} We compute degrees at infinity, using $O(z^j)$ for Laurent terms of degree at most $j$ over $k$. We have $u_0=h_0$ and $u_i=O(z^{-1})$ for $1\le i<r$. Indeed solve~\eqref{eq:7} for $u_i$ with $n=i$, using $h_i\in k$ and $\deg E_{i,m}<M_i$ for $m<i$. Put $H=-P_0h_0\ne0$.

For a polynomial $f\in k[z]$ of degree $m>0$, $[k(z):k(f)]=m$. The powers $1,z,\ldots,z^{m-1}$ span by the equation for $z$, and are independent after clearing denominators since the resulting leading degrees are distinct modulo $m$.

\medskip\Needspace{3\baselineskip}\noindent \textbf{Step 4. Nonexceptional case.} Here $r=s$. Equation~\eqref{eq:8} at $m=r,r+1$ gives $u_r=H+O(z^{-1})$ and $u_{r+1}=(\sum_j c_j)H+O(z^{-1})$. For $r=1$ these are the exact identities $u_1=c_1 h_0=H$ and $u_2=c_1H$. For $r>1$ all lower moments $u_1,\ldots,u_{r-1}$ contribute only $O(z^{-1})$. Both leading terms are nonzero. Thus $h_r,h_{r+1}$ have degrees $M_r,M_{r+1}$. These degrees are coprime since $M_{r+1}=qM_r+1$. The index of $k(h_r,h_{r+1})$ in $k(z)$ divides both and is one, whereas $[k(z):k(h_r)]=M_r$.

\medskip\Needspace{5\baselineskip}\noindent \textbf{Step 5. Exceptional case.} Here $q=2$ and $r=s-1$. Put $A=-CP(1)\ne0$, $B=H-A$, $\sigma=\sum_{j=1}^s c_j$ and $N=2^r$. Since the free parameters differ from one, $P(1)\ne0$. Equation~\eqref{eq:8} at $m=r$ gives $u_r=Az+B+O(z^{-1})$. The recurrence with characteristic polynomial $(X-1)P(X)$ holds for the full moment sequence since every $c_j$ is a root. Its coefficient of $X^r$ is $-\sigma$ and its constant term is $-P_0$, so
\[
u_{r+1}=\sigma u_r+P_0u_0+O(z^{-1})=\sigma u_r-H+O(z^{-1}).
\]

The error comes from $u_1,\ldots,u_{r-1}$ and is zero when $r=1$. In~\eqref{eq:7} the largest degree of $E_{n,m}$ for $m<n$ is $M_n-1$, attained only for $m=n-1$ by omitting $z$, with coefficient one. Since $M_r=N-1$, the top two terms of $h_r$ both come from $z^{N-1}u_r$. For $h_{r+1}$, the term $z^{2N-1}u_{r+1}$ is supplemented by $E_{r+1,r}u_r$, whose leading term is $Az^{2N-1}$. All terms with $m<r$ have degree at most $2N-2$. Thus
\[
\begin{aligned}
h_r&=Az^N+Bz^{N-1}+O(z^{N-2}),\\
h_{r+1}&=\sigma Az^{2N}+(\sigma B-H+A)z^{2N-1}+O(z^{2N-2}).
\end{aligned}
\]

Set $g=h_{r+1}-(\sigma/A)h_r^2$. The terms of degree $2N$ cancel, and
\[
[z^{2N-1}]g=(\sigma B-H+A)-2\sigma B
=(\sigma+1)(A-H)\ne0 .
\]

Indeed $\sigma>0$, $A\in\mathbb R^\times$ and $H$ is a nonzero real multiple of $h_0$, which is transcendental over $\mathbb R$. This nonvanishing holds in the state field, so it requires no assumption on the numerical initial output. Now $k(h_r,h_{r+1})=k(h_r,g)$, and its index in $k(z)$ divides both $N$ and $2N-1$. Thus $k(h_r,h_{r+1})=k(z)$, while $[k(z):k(h_r)]=N$.

In both cases $\mathcal F_{D_*}=k(h_r)$ and $\mathcal F_{D_*+1}=k(h_r,h_{r+1})$. The former is the entire state field precisely for $s=1$. When $s\ge2$, the strict inclusion forces $h_{D_*}\notin\mathcal F_{D_*}$, whereas $h_{D_*+1}\in\mathcal F_{D_*+1}$. Together with the lower bound in Corollary~\ref{th:6.3} this gives the stated minimum.
\end{proof}

\medskip\Needspace{3\baselineskip}\noindent \textbf{Remaining question.} For $s\ge2$ and $d\ge2$, does $L_{\min}\le D+1$ always hold? All dimension bounds concern exact tails and give no lower bound for other sequences with the same limit.

\section*{AI disclosure}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used to develop and check the arguments, investigate related work, draft and revise the manuscript, and prepare and check the \LaTeX{} source and PDF. Its contributions included the scalar mixture result, the formal coefficient separation proof and the comparison with the orbit dimension problem. Claude Opus 5.6 provided AI review of successive drafts and proposed the functional independence proof for real data, the one-input classification and the rational prediction results. Claude Opus 5.6 also suggested using \cite{DZ} to obtain the two possible lengths for one product and treating the two-variable case. ChatGPT checked and adapted the arguments and developed the inverse-branch proof of the full classification in Theorem~\ref{th:6.4}. Claude Opus 5.6 identified the connection to Kakeya's work and proposed the nonexceptional one-input argument and the two-product exceptional case. ChatGPT developed the degree cancellation argument for arbitrary exceptional mixtures in Theorem~\ref{th:6.5}.

\end{document}